\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A counterexample to Farr's conditional negative correlation conjecture}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\A}{\mathcal A}
\newcommand{\C}{\mathcal C}
\newcommand{\Pp}{\mathbb P}
\title{A counterexample to Farr's conditional negative correlation conjecture}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Colour the vertices of a graph independently and uniformly from a fixed
palette. Condition on three designated colours having independent
colour classes. We construct a finite simple graph on which the events
that two further colour classes are independent are positively
correlated under this conditioning. This disproves a conjecture of
Farr recorded by Kahn and Neiman. A clique of eight vertices in the
base graph of a blow-up prescribes eight sign vectors.
Comparing sums of three, four and five vectors gives the strict inequality.
\end{abstract}

\section{The conditional inequality}

Let $G$ be a finite simple graph. Each vertex independently receives
one of $n$ ordinary colours, each with probability $p$, or an extra
symbol with probability $1-np$, where $0\le p\le 1/n$.
For a set $T$ of ordinary colours let $\A_T$ be the event that
each colour in $T$ has an independent colour class.
Farr's conjecture, in the formulation of Kahn and Neiman
\cite[Conjecture~18, p.~17]{KN}, asks whether
\begin{equation}\label{eq:farr}
 \Pp(\A_I\cap\A_J\mid\A_K)
 \le \Pp(\A_I\mid\A_K)\Pp(\A_J\mid\A_K)
\end{equation}
holds for pairwise disjoint $I,J,K$ whenever $\Pp(\A_K)>0$.
Kahn and Neiman give a counterexample to a stronger proposal of Welsh
in which any downward closed family may replace the independent sets.
They leave the graph case open.

Write $f_k=\Pp(\A_T)$ for $|T|=k$, which is well defined
by symmetry. We will use
\[
 q=10^6,\qquad n=q,\qquad p=1/q.
\]
There is no mass on the extra symbol.
\begin{theorem}\label{thm:main}
For each integer $M\ge 10^9$ there is a simple graph on
$M(80q+1630)$ vertices such that
\[
 f_3 f_5 > f_4^2 .
\]
In particular, \eqref{eq:farr} fails for $K=\{1,2,3\}$,
$I=\{4\}$ and $J=\{5\}$.
\end{theorem}
Indeed, $f_3>0$ since every vertex can receive colour $6$.
The two sides of \eqref{eq:farr} for the indicated sets are
$f_5/f_3$ and $(f_4/f_3)^2$. One may also merge all but the
first five colours into the extra symbol, obtaining the same violation
with $n=5$ and $p=10^{-6}$.

The bivariate chromatic polynomial of Dohmen, P\"onitz and Tittmann
\cite[p.~69]{DPT} counts colourings from $q$ colours with $k$
designated colours required to have independent classes. Thus
$P(G;q,k)=q^{|V(G)|} f_k$ in the uniform model. The theorem gives
a failure of log-concavity in $k$ for fixed $q$.
Seymour's counterexample \cite{Seymour} concerns log-concavity
along the diagonal $P(G;q,q)$, where every colour is restricted
and the palette size varies. A common feature is the use of
blow-ups of a fixed graph, with six parts in Seymour's construction
as described in \cite[Theorem~1.2]{Fadnavis}.

\section{Encoding signs in a graph}

Use the $40$ coordinates in
\[
 \C=\{0,1,2,3\}\times \binom{\{0,1,2,3,4\}}{2}.
\]
Define three vectors $A_i$ for $0\le i<3$ and five vectors $B_j$
for $0\le j<5$ in $\{-1,1\}^{\C}$ by
\[
 A_i(a,F)=1-2\mathbf{1}_{a=i},\qquad
 B_j(a,F)=1-2\mathbf{1}_{j\in F}.
\]
Each has squared norm $40$. For distinct indices within each family,
and all indices across families, their inner products satisfy
\begin{equation}\label{eq:gram}
 \langle A_i,A_{i'}\rangle=0,\qquad
 \langle B_j,B_{j'}\rangle=-8,\qquad
 \langle A_i,B_j\rangle=4 .
\end{equation}
Two distinct $A$'s disagree on $20$ coordinates. Two distinct
$B$'s disagree on $24$, since six pairs $F$ contain exactly one
of the two indices. For the last identity, the two signs depend on
different factors of $\C$ and have respective means $1/2$ and $1/5$.

Build a base graph $H$ on $88$ vertices, called types.
Each coordinate $c$ gives a pair of adjacent sign types $(c,+1)$
and $(c,-1)$, each of weight $q$. There are also eight
\emph{selectors}, one for each vector $A_i$ and $B_j$, of weights
$210$ and $200$ respectively. Join all distinct selectors to one another.
Join the selector for $v$ to $(c,-v(c))$ for every $c$.
There are no other edges. To form $G$, replace each type $t$ by
an independent set of $M w_t$ vertices, where $w_t$ is its weight.
Join two such parts completely if their types are adjacent in $H$
and leave them nonadjacent otherwise. This gives the claimed order,
since the selector weights sum to $1630$.

An independent set in $H$ uses at most one selector and at most one
sign at each coordinate. We can enlarge it to use exactly one sign
at every coordinate. If it contains a selector, its vector determines
all these signs. Otherwise we can choose the missing signs freely.
We call an independent set with exactly one sign at each coordinate
a \emph{support}. Different colours may use the same support.

\section{The cost of prescribing supports}

Fix $k\in\{3,4,5\}$ designated colours. Choose a support $U_i$ for
each of them and let $E$ be the event that every occurrence of
colour $i$ is in a part whose type belongs to $U_i$. All remaining
colours may be used everywhere. Write
\[
 m_t=\#\{i:t\notin U_i\},\qquad
 L=\sum_{t\in V(H)} w_t\bigl[-\log(1-m_t/q)\bigr].
\]
Independence across vertices gives
\begin{equation}\label{eq:cost}
 \Pp(E)=\prod_{t\in V(H)}(1-m_t/q)^{M w_t}=\exp(-ML).
\end{equation}
Every such $E$ forces the designated colour classes to be independent.
Conversely, if these classes are independent, the types actually
used by each colour form an independent set in $H$, since adjacent
types are completely joined in $G$. Enlarge those sets to supports.
Thus the event measured by $f_k$ is a union of at most $2^{88k}$
events of the form \eqref{eq:cost}. We will use a single event
for each of $k=3,5$ and a union bound for $k=4$.

Let $S$ be the sum of the $k$ sign vectors specified by the supports.
Let $u$ count supports with no selector and $b$ those with a $B$
selector, counting multiplicities. Put
\[
 D=210u+10b,\qquad W=10k^2+D+\frac{\norm{S}^2}{4}.
\]
\begin{lemma}\label{lem:cost}
For every choice of the supports,
\[
 L=40k+\frac{1420k+W+\varepsilon}{q},
 \qquad 0\le\varepsilon\le 1/10 .
\]
\end{lemma}
\begin{proof}
For $0\le x\le 5/q$,
\[
 x+x^2/2\le -\log(1-x)\le x+x^2/2+x^3.
\]
Indeed, integrate $1/(1-t)=1+t+t^2/(1-t)$ from $0$ to $x$,
using $1/(1-t)\le 2$ on this interval.

For the two sign types at $c$ the missing counts are
$(k-S(c))/2$ and $(k+S(c))/2$. Their combined linear and quadratic
terms, including the weight $q$, are
\[
 k+\frac{k^2+S(c)^2}{4q}.
\]
Summing over $c$ gives $40k+(10k^2+\norm{S}^2/4)/q$.
For the selectors keep only the linear term.
Each support excludes selector weight $1630-210=1420$ if it
uses an $A$, another $10$ if it uses a $B$ instead, and an extra
$210$ over the baseline if it has no selector. Their total linear
term is therefore $(1420k+D)/q$.
All omitted terms are nonnegative. The bounds above give
\[
 0\le q\varepsilon\le
 80\cdot 5^3+1630\left(\frac{5^2}{2}+\frac{5^3}{q}\right)
 <\frac{q}{10},
\]
as required.
\end{proof}

\section{Comparing three, four and five colours}

The paired signs make the leading term of $L$ independent of the
choice of supports. At the next order the $B$ selectors cost more
than the $A$ selectors, but their negative pairwise inner products
make a sum of five distinct $B$'s particularly short.
The following comparison is the reason for the difference of
$10$ between the selector weights.

\begin{lemma}\label{lem:middle}
There are supports giving $W=120$ for $k=3$ and $W=310$ for $k=5$.
Every choice for $k=4$ has $W\ge216$.
\end{lemma}
\begin{proof}
Use each $A$ once for $k=3$, giving $\norm{S}^2=120$ and $D=0$.
Use each $B$ once for $k=5$, giving
$\norm{S}^2=5\cdot40-2\binom{5}{2}\cdot8=40$ and $D=50$.
These give the stated values of $W$.

Now let $k=4$. If $u\ge1$ then $D\ge210$ already suffices.
Otherwise let $r$ count unordered pairs of positions carrying the
same $A$ selector. By \eqref{eq:gram}, even with repetitions among
the $B$'s, we have
\[
 \norm{S}^2+40b
 \ge 160+80r+8b(4-b)-16\binom{b}{2}+40b .
\]
Here the $160$ comes from the four diagonal terms, and each pair
of $B$'s has inner product at least $-8$. If $b=0$ then $r\ge1$
since there are just three $A$'s. Using $r\ge0$ otherwise gives
\[
\begin{array}{c|rrrrr}
 b&0&1&2&3&4\\ \hline
 \text{lower bound on }\norm{S}^2+40b&240&224&256&256&224 .
\end{array}
\]
Thus $W\ge160+224/4=216$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $L_3,L_5$ be the costs for the supports just constructed and
let $L_4$ be the least cost among all choices for four colours.
By Lemmas~\ref{lem:cost} and~\ref{lem:middle},
\[
 2L_4-L_3-L_5
 \ge \frac{2\cdot216-120-310-2/10}{q}
 =\frac{9}{5q}.
\]
The covering argument in Section~3 gives
\[
 f_3 f_5\ge e^{-M(L_3+L_5)},\qquad
 f_4^2\le 2^{704}e^{-2ML_4}.
\]
Since $9M/(5q)\ge1800>704\log 2$, the first lower bound strictly
exceeds the second upper bound.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project treats the single finite instance
$M=10^9$, with the uniform distribution on all vertex colourings
from $10^6$ colours. Its entry point is \texttt{Farr.counterexample}.
The proof above is independent of the formalization.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}